\documentclass[11pt,reqno]{amsart}
\usepackage[T1]{fontenc}
\usepackage{lmodern,amsmath,amssymb,amsthm,mathtools}
\usepackage[letterpaper,textwidth=15.65cm,textheight=22.55cm,
            centering,headsep=17pt]{geometry}
\usepackage{microtype,xcolor,needspace}
\definecolor{ink}{HTML}{194B65}
\usepackage[unicode,colorlinks=true,allcolors=ink,bookmarksnumbered]{hyperref}
\ifdefined\pdfgentounicode\pdfgentounicode=1\fi
\ifdefined\pdfinterwordspaceon\pdfinterwordspaceon\fi
\allowdisplaybreaks[1]
\newtheorem{theorem}{Theorem}[section]
\newtheorem{lemma}[theorem]{Lemma}

\theoremstyle{remark}

\numberwithin{equation}{section}

\newcommand{\R}{\mathbb R}

\newcommand{\ind}{\mathbf 1}

\DeclareMathOperator{\dist}{dist}

\usepackage{esint,bm,mathrsfs}

\newcommand{\E}{\mathbb E}

\newcommand{\Prob}{\mathbb P}

\title[Centered Maximal Averages of a Box]{Centered Maximal Averages of a Box}
\author[Y. Peng]{Yibo Peng\textsuperscript{1}}
\author[H. Tang]{Haotian Tang\textsuperscript{1}}
\author[Z. Zheng]{Zhihao Zheng\textsuperscript{2}}
\makeatletter
\renewcommand{\@setauthors}{%
  \begingroup
    \centering\author@andify\authors
    \vskip 12pt
    {\normalsize\scshape\authors\par}
    \vskip 5pt
    {\footnotesize
      \textsuperscript{1}\,School of Mathematical Sciences, Beijing Normal University, Beijing, China\par
      \textsuperscript{2}\,School of Physics and Astronomy, Beijing Normal University, Beijing, China\par}
    \vskip 6pt
  \endgroup}
\makeatother
\date{}
\hypersetup{pdftitle={Centered Maximal Averages of a Box},pdfauthor={Yibo Peng, Haotian Tang, Zhihao Zheng}}

\begin{document}
\begin{abstract}
For the indicator of any axis-parallel box in $\R^d$ we prove the sharp weak $(1,1)$ inequality with constant one for centered cube averages. The same upper bound holds along each fixed locally absolutely continuous nondecreasing chain of rectangular half-widths with at least one half-width tending to infinity. It is sharp when the rectangles shrink to a point at the other end.
\end{abstract}
\maketitle
\section{Introduction}

Aldaz \cite{A} proved that the weak $(1,1)$ constants of the centered cube maximal operator on general inputs tend to infinity with dimension. The geometry of the input therefore matters for bounds uniform in dimension. For centered Euclidean balls, Aldaz and P\'erez L\'azaro \cite{AP} obtained constant one on radial decreasing data. Even for an indicator, a box with unequal sides lacks the rotational symmetry of that problem. We consider the distribution of its averages along a prescribed chain.

Fix $s_i>0$ and, by translation, take $Q=\prod_{i=1}^d[-s_i,s_i]$. For $l\in\R$ put $R_l=\prod_i[-r_i(l),r_i(l)]$ and
\[
 A_l(x)=\frac{|Q\cap(x+R_l)|}{|R_l|},\qquad M(x)=\sup_{l\in\R} A_l(x).
\]
Assume that each $r_i$ is positive, nondecreasing and locally absolutely continuous, and at least one tends to infinity as $l\to\infty$. Continuity in $l$ allows the supremum to be taken over rational parameters.
\begin{theorem}\label{main}
For every $\lambda>0$,
\[
 \lambda|\{x:M(x)>\lambda\}|\le |Q|.
\]
If every $r_i(l)\to0$ as $l\to-\infty$, then $\sup_{\lambda>0}\lambda|\{M>\lambda\}|=|Q|$.
\end{theorem}
This covers cubes $r_i=e^l$ and anisotropic dilations $r_i=c_i e^{\alpha_i l}$ for $c_i,\alpha_i>0$. All points use the same family of admissible shapes. Allowing the half-widths to vary independently would give a different operator.

\section{Overlap in one coordinate}
For a single pair $s,r>0$ write $h(x)=|[-s,s]\cap[x-r,x+r]|/(2r)$. Put $b=\min(1,s/r)$ and $m=h/b$. Direct computation of the overlap length gives
\[
 m(x)=\begin{cases}
 1& |x|\le|s-r|,\\
 (s+r-|x|)/(2\min(s,r))& |s-r|<|x|<s+r,\\
 0& |x|\ge s+r .
 \end{cases}
\]
Call the middle region the sloping part and denote its indicator by $B$. The normalization can be checked by integrating first in the center of the averaging interval. Fubini gives
\[
 \int_{\R}h(x)\,dx
 =\frac1{2r}\int_{-s}^s\int_{\R}\ind_{\{|x-u|\le r\}}\,dx\,du
 =\frac1{2r}\int_{-s}^s2r\,du=2s .
\] Under the probability measure $h(x)\,dx/(2s)$ the plateau has mass $b|s-r|/s$, so
\[
 \Prob(B=1)=p=\min(s,r)/\max(s,r).
\]
On either sloping interval the Jacobian in the variable $m$ is $2\min(s,r)$. On these intervals $h=bm$, and the two contributions to the measure add to
\[
 2\,\frac{bm}{2s}\,2\min(s,r)\,dm=2pm\,dm,\qquad
 \frac{b\min(s,r)}s=\frac{\min(s,r)}{\max(s,r)}=p .
\]
Dividing by the mass $p$ yields conditional density $2m$ on $(0,1)$. Thus for $z\ge0$,
\[
 \Prob(-\log m>z\mid B=1)=\int_0^{e^{-z}}2u\,du=e^{-2z}.
\]
On the complementary plateau $m=1$, so the loss is zero there.

In $d$ dimensions $A_l=\prod_i h_i$. Set $dP_l=A_l(x)\,dx/|Q|$ and $T_l(x)=-\log A_l(x)$, using $+\infty$ at zero. Under $P_l$ the coordinates are independent, so the joint law of $T_l$ and the slope indicators is represented by
\begin{equation}\label{law}
 T=t+\sum_i B_i E_i,\qquad t=\sum_i\log^+(r_i/s_i).
\end{equation}
Here $\log^+u=\max(0,\log u)$, the $B_i$ are independent Bernoulli variables of parameters $p_i$, and the $E_i$ are independent exponentials of rate two independent of all $B_i$. This is a statement at each fixed $l$. We will also need a separate bound at fixed spatial points.

\section{A weighted occupation identity}
For almost every $l$ put
\[
 a_i=(\log r_i)',\qquad \sigma_i=\begin{cases}1&r_i<s_i,\\-1&r_i\ge s_i,\end{cases}
 \qquad k(l)=\sum_{r_i(l)\ge s_i}a_i(l) .
\]
Writing $k$ for $k(l)$, we have $t'=k$ and $p_i'=\sigma_i a_i p_i$ almost everywhere, since $a_i=0$ almost everywhere on $r_i=s_i$. Define
\[
 V_l(x)=k+\tfrac12\sum_i\sigma_i a_i B_i(x).
\]
Each coordinate contributes either $a_iB_i/2$ or $a_i(1-B_i/2)$, so $V_l$ is nonnegative. Choose nonnegative Borel representatives for all $a_i$, setting them to zero where the derivative does not exist. For example, use the limit of the forward difference quotients with steps $1/n$ where the limit is finite, and zero otherwise, modifying on the Borel set of nondifferentiability. Each $B_i(x)$ is determined by the strict inequalities $|s_i-r_i(l)|<|x_i|<s_i+r_i(l)$. Hence $V_l(x)$ and $T_l(x)$ are jointly Borel measurable in $(l,x)$, as required when the order of integration is reversed below.

\begin{lemma}\label{occ}
Since $P_l(T_l=+\infty)=0$, we may set $g(+\infty)=0$. For every nonnegative Borel function $g$ on $[0,\infty)$,
\[
 \int_\R\int V_l(x)g(T_l(x))\,dP_l(x)\,dl\le \int_0^\infty g(u)\,du .
\]
Equality holds if all widths tend to zero at the left end.
\end{lemma}
\begin{proof}
First take $g$ continuous with compact support and $G(z)=\int_0^z g(u)\,du$. Write $F(l)=\E G(T)$ using \eqref{law}. For a subset $J\subset\{1,\ldots,d\}$ define
\[
 \pi_J(l)=\prod_{i\in J}p_i(l)\prod_{i\notin J}(1-p_i(l)),\qquad
 H_J(u)=\E G\left(u+\sum_{i\in J}E_i\right).
\]
Conditioning on the active set $\{i:B_i=1\}$ gives
$F(l)=\sum_J\pi_J(l)H_J(t(l))$. The empty set contributes $\pi_\varnothing(l)G(t(l))$. Each $H_J$ is Lipschitz with constant $\|g\|_\infty$ and dominated convergence gives $H_J'(u)=\E g(u+\sum_{i\in J}E_i)$. The widths are bounded away from zero on compact parameter intervals. Their logarithms, the positive parts entering $t$ and the probabilities $p_i$ are therefore locally absolutely continuous. A Lipschitz function composed with such a $t$ is locally absolutely continuous, so the same holds for the finite sum defining $F$.

The derivative through $t$ contributes $t'\E g(T)$. To compute the other terms, freeze $t$ and all probabilities except $p_i$. The dependence on $p_i$ is affine. With $Z_i=t+\sum_{j\ne i}B_jE_j$, the conditional expectation after averaging over $B_i$ is
\[
 (1-p_i)G(Z_i)+p_iG(Z_i+E_i).
\]
Its slope in $p_i$ is the difference of the two values of $G$. This formula uses no division by $1-p_i$ and is valid even at $p_i=1$. Summing the derivative contributions gives
\[
 F'=k\E g(T)+\sum_i p_i'\E[G(Z_i+E_i)-G(Z_i)].
\]
For fixed $z$ the fundamental theorem of calculus and the exponential tail give
\[
 \E[G(z+E_i)-G(z)]=\int_0^\infty g(z+v)e^{-2v}\,dv
 =\tfrac12\E g(z+E_i).
\]
Independence gives $p_i\E g(Z_i+E_i)=\E[B_i g(T)]$. Substituting $p_i'=\sigma_i a_i p_i$ now yields
\[
 F'(l)=k\E g(T)+\tfrac12\sum_i\sigma_i a_i\E[B_i g(T)]
 =\int V_l(x)g(T_l(x))\,dP_l(x).
\] This calculation also counts the atom corresponding to the joint plateau.

As $l\to\infty$, $t\to\infty$, so $F(l)\to\int g$. At the left end $F$ has a nonnegative limit by monotonicity. If all radii shrink there, $t=0$ eventually and $\Prob(\exists i:B_i=1)\le\sum_i p_i\to0$, giving limit zero. Integration proves the assertion for the continuous tests. For the extension to Borel tests, denote the left side evaluated on $\ind_E$ by $\mu(E)$. Countable additivity follows from monotone convergence. A continuous compactly supported majorant of $\ind_{[0,R]}$ gives $\mu([0,R])<\infty$. For a compact $K\subset[0,\infty)$ use the continuous tests $(1-n\dist(u,K))_+$, which decrease to $\ind_K$ and have common compact support. This gives $\mu(K)\le |K|$, with equality in the shrinking case. Inner regularity of both locally finite Borel measures on the half-line gives the corresponding statement on Borel sets. Approximation from below by simple functions finishes the proof.
\end{proof}

\section{From fixed points to a level set}
For fixed $x$, once $A_l(x)>0$ it remains positive for larger $l$, since each intersection retains positive length. On compact intervals of positivity $T_l(x)$ is absolutely continuous by the overlap formula. On a plateau the derivative of $-\log h_i$ is zero for $r_i<s_i$ and $a_i$ for $r_i>s_i$. On the sloping part it is
\[
 a_i\left(1-\frac{r_i}{s_i+r_i-|x_i|}\right)\le a_i/2,
\]
because the overlap length $s_i+r_i-|x_i|$ is positive and at most $2r_i$. To see the comparison with $V_l$ explicitly, on this part $B_i(x)=1$. If $r_i<s_i$ its contribution is $a_iB_i/2=a_i/2$. If $r_i\ge s_i$ it is $a_i-a_iB_i/2=a_i/2$ as well. At a transition radius a nondecreasing width can stay constant on an interval, where both derivatives vanish. The remaining transition points are negligible. Summing proves
\begin{equation}\label{der}
 \frac{d}{dl}T_l(x)\le V_l(x)\quad\text{almost everywhere on the positive range.}
\end{equation}
The derivative need not be positive.

\begin{proof}[Proof of Theorem~\ref{main}]
Only $0<\lambda<1$ needs consideration. Put $L=-\log\lambda$ and fix $h>0$. If $M(x)>\lambda$, some $l_0$ has $T_{l_0}(x)<L$. Eventually $T_l(x)>L+h$ since $A_l\le e^{-t}$. Between these parameters apply the chain rule to the Lipschitz composition $\min(h,\max(0,T_l(x)-L))$. At either corner, $T_l(x)=L$ or $T_l(x)=L+h$, the derivative of $T_l(x)$ with respect to $l$ vanishes almost everywhere on the corresponding level set. The composition therefore has derivative zero there as well. Its net change is $h$, and \eqref{der} gives
\[
 h\ind_{\{M>\lambda\}}(x)\le\int_\R\ind_{\{L<T_l(x)<L+h\}}V_l(x)\,dl .
\]
Outside the level set the inequality follows by positivity. On the indicated band $\lambda\,dx/|Q|=e^{T_l-L}dP_l$. Tonelli's theorem and Lemma~\ref{occ} therefore yield
\[
 \frac{\lambda|\{M>\lambda\}|}{|Q|}
 \le\frac1h\int_L^{L+h}e^{u-L}\,du=\frac{e^h-1}{h}.
\]
Send $h$ to zero. If the widths shrink to zero as $l\to-\infty$, every interior point of $Q$ admits an averaging rectangle entirely inside $Q$. Hence $M=1$ there and the reverse bound follows as $\lambda\uparrow1$.
\end{proof}
The argument uses the product law of the average of one indicator. For a sum of indicators the logarithmic loss no longer splits into independent coordinate losses, so the occupation identity supplies no corresponding general weak estimate.

\Needspace{5\baselineskip}
\section*{Lean formalization}
Lean 4 source files associated with this paper are available in the
\href{https://github.com/alizeisnotalice/PTZ-Lean/tree/main/Papers/centered-maximal-averages-of-a-box}{PTZ Lean repository}. The files include auxiliary results and results stated under explicit hypotheses. Their coverage of the theorems in this paper has not been independently verified, and a complete formal verification of the paper is not claimed.

\section*{Declaration of AI use}
OpenAI Codex assisted with mathematical reasoning, literature searches, drafting and typesetting. The authors are responsible for the statements, proofs and references in this manuscript.


\begin{thebibliography}{99}
\bibitem{A} J. M. Aldaz, \href{https://annals.math.princeton.edu/2011/173-2/p10}{\emph{The weak type $(1,1)$ bounds for the maximal function associated to cubes grow to infinity with the dimension}}, Ann. of Math. (2) \textbf{173} (2011), 1013--1023.
\bibitem{AP} J. M. Aldaz and J. P\'erez L\'azaro, \href{https://arxiv.org/abs/0906.4652}{\emph{The best constant for the centered maximal operator on radial decreasing functions}}, Math. Inequal. Appl. \textbf{14} (2011), 173--179.
\end{thebibliography}
\end{document}